\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,enumitem}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Continuity for one-dimensional percolation with irregular couplings heavier than the inverse square},pdfauthor={Yan Ru Pei},pdfkeywords={long-range percolation, continuity of the phase transition, renormalization, inverse-square interaction}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\setlist[enumerate]{itemsep=2pt,topsep=4pt}
\setlist[itemize]{itemsep=2pt,topsep=4pt}

\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\cl}{\mathcal C}
\newcommand{\ch}{\mathcal J}
\newcommand{\hf}{\mathcal K}
\newcommand{\HH}{\mathcal H}
\newcommand{\Reg}{\mathrm{Reg}}
\newcommand{\ind}{\mathbf 1}

\DeclareMathOperator{\Var}{Var}
\newcommand{\paperdoi}{10.5281/zenodo.25610510}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother

\title{Continuity for one-dimensional percolation with irregular\\couplings heavier than the inverse square}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 24, 2026\\[3pt]\small\href{https://doi.org/\paperdoi}{\texttt{https://doi.org/\paperdoi}}}

\begin{document}
\maketitle

\begin{abstract}
In independent percolation on \(\Z\), join \(x\) and \(y\) with probability \(1-e^{-\lambda J_{|x-y|}}\), where \(\sum_nJ_n<\infty\). Bäumler and Hutchcroft conjectured that there is no infinite cluster at the critical value \(\lambda_c\) whenever \(n^2J_n\to\infty\). We prove this if, in addition, \(n^2J_n\le(\log n)^C\) for some \(C\) and all large \(n\). Nothing is assumed about the regularity of \(J\), and \(n^2J_n\) may tend to infinity as slowly as one likes. Much larger couplings are allowed at sparse distances: if \(n_{i+1}\ge n_i^{1+a}\) with \(a>0\), then \(J_{n_i}\) may be as large as \(n_i^{-1+o(1)}\). For example, one may take \(J_n=n^{-2}\log\log n\) and raise it to \(\exp((\log\log n)^2)/n\) at the distances \(n=2^{2^i}\). A second theorem treats heavy tails that sit on few distances, for example \(J_n=2^{-i}\) at \(n=2^{2^i}\). In the proof of the first theorem blocks are joined level by level inside a much longer interval. A failure to join two blocks is charged to a chain of nested blocks around the place of the failure. Therefore the probability of a failure at a single level need not be small compared with the reciprocal of the number of levels. The large couplings are harmless because a small cluster rarely crosses an interval that is much longer than their distances. It would have to pass many places that are filled by large clusters.
\end{abstract}

\section{Introduction}

\subsection{Results}

Let \(J=(J_n)_{n\ge1}\) with \(J_n\ge0\) and \(\sum_nJ_n<\infty\). For \(\lambda\ge0\) open each pair \(\{x,y\}\subset\Z\) independently with probability \(1-\exp(-\lambda J_{|x-y|})\), and let
\[
 \theta(\lambda)=\Pp_\lambda(0\leftrightarrow\infty),\qquad \lambda_c=\inf\{\lambda:\theta(\lambda)>0\},\qquad \Phi(N)=\sum_{n\ge1}\min(n,N)J_n .
\]
If \(n^2J_n\) has a limit in \((0,\infty)\), then \(\theta(\lambda_c)>0\), by Aizenman and Newman \cite{AN}; see also \cite{DGT}. If \(J_n\ge cn^{-s}\) with \(s<2\), then \(\theta(\lambda_c)=0\), by Berger \cite{Be}. Bäumler and Hutchcroft \cite[pp.~3 and~5]{BH} conjectured that \(\theta(\lambda_c)=0\) under the minimal assumption
\begin{equation}\label{eq:heavy}
 n^2J_n\longrightarrow\infty .
\end{equation}
Under \eqref{eq:heavy} one has \(0<\lambda_c<\infty\) \cite{NS}. The conjecture is known if \(J_n\ge cn^{-2}(\log(e+n))^\kappa\) for all \(n\ge1\), with \(\kappa>2\) \cite{P1}, and if \(J\) is close to a regular envelope or its large couplings are arranged in a suitable way \cite{Hu,P3,P4,P5}. Here we prove it for couplings without any regularity, as long as they are not too large, or are large at sparse distances only.

\begin{theorem}\label{thm:gaps}
Assume \eqref{eq:heavy}, and let \(a>0\) and \(C<\infty\). Let \(\mathcal E=\{n_1<n_2<\cdots\}\) be a set of distances, finite or infinite or empty, with \(n_{i+1}\ge n_i^{1+a}\) for all \(i\). Suppose that \(n^2J_n\le(\log n)^C\) for all large \(n\notin\mathcal E\), and \(J_n\le n^{-1+o(1)}\) for \(n\to\infty\) in \(\mathcal E\). Then \(\theta(\lambda_c)=0\).
\end{theorem}

So \(n^2J_n\) may oscillate in an arbitrary way between a function that tends to infinity as slowly as one likes and a power of \(\log n\), and at sparse distances it may be much larger. For example, let \(f\ge0\) with \(f(n)\to\infty\) and \(f(n)\le(\log n)^C\), and
\begin{equation}\label{eq:spikes}
 J_n=\frac{u(n)}n\quad\text{for }n=2^{2^i},\ i\ge1,\qquad J_n=\frac{f(n)}{n^2}\quad\text{for all other }n\ge3,
\end{equation}
where \(u(n)=(\log_2n)^c\) with \(c>0\), or \(u(n)=\exp((\log\log n)^2)\), or any other \(u(n)=n^{o(1)}\) for which \(n^2J_n\to\infty\). For \(f(n)=\log\log n\) and \(u(n)=(\log_2n)^c\), \(c>1\), this was named in \cite[Section~8]{P3} as the first of the simplest cases that were left open. There the large couplings are too sparse to be of use, and for \(c>1\) they are too large for the methods of \cite{P3}.

Theorem~\ref{thm:gaps} follows from a criterion that needs only infinitely many good stretches of scales.

\begin{theorem}\label{thm:main}
Assume \eqref{eq:heavy}. Suppose that for some \(C_0<\infty\) and \(\eps>0\) there are pairs \(1\le D<N\) of integers, with \(N\) arbitrarily large, such that
\begin{enumerate}[label=(\Alph*)]
\item \(\sum_{n>D}\min(n,N)J_n\le(\log N)^{C_0}\);
\item \(N\ge D\,\Phi(D)^3\exp\bigl((\log N)^\eps\bigr)\).
\end{enumerate}
If \(\theta(\lambda)>0\), then \(\theta(\lambda')>0\) for some \(\lambda'<\lambda\). In particular \(\theta(\lambda_c)=0\).
\end{theorem}

With \(D=1\) the criterion says that \(\Phi(N)\le(\log N)^{C_0}\) for infinitely many \(N\).

\begin{proof}[Proof of Theorem~\ref{thm:gaps}]
The \(n\notin\mathcal E\) contribute to \(\Phi(N)\) at most
\[
 C'+\sum_{2\le n\le N}\frac{(\log n)^C}n+N\sum_{n>N}\frac{(\log n)^C}{n^2}\le C''(\log N)^{C+1} .
\]
If \(\mathcal E\) is finite or empty, we take \(D=1\). Otherwise let \(0<b<a/(1+a)\), so that \(1+a'=(1+a)(1-b)>1\), and take \(D=n_i\) and \(N=\lfloor n_{i+1}^{1-b}\rfloor\) for large \(i\). The \(n_j\) grow at least doubly exponentially. So \(N\sum_{j>i}J_{n_j}\le n_{i+1}^{1-b}\sum_{j>i}n_j^{-1+o(1)}\to0\), and (A) holds. We claim that \(\Phi(D)\le D^{o(1)}\). For every \(\eta>0\) we have \(n_jJ_{n_j}\le n_j^\eta\) for large \(j\), and at most \(C_a\log\log D\) of the \(n_j\) are at most \(D\). So these \(n_j\) contribute at most \(C_\eta+C_aD^\eta\log\log D\) to \(\Phi(D)\). The \(n_j>D\) contribute at most \(1\), and the \(n\notin\mathcal E\) at most a power of \(\log D\). Since \(D\le(N+1)^{1/(1+a')}\), it follows that \(D\,\Phi(D)^3\le N^{1-c}\) for some \(c>0\), and (B) holds.
\end{proof}

Theorem~\ref{thm:main} also covers somewhat larger couplings. For example, let \(J_n=n^{-1+\sigma}\) at \(n=2^{2^i}\), with \(0<\sigma<\frac15\), and \(J_n=f(n)/n^2\) for all other \(n\ge3\). Take \(D=2^{2^i}\) and \(N=\lfloor D^{2(1-\sigma)}\rfloor\). Then \(NJ_{D^2}\le1\) and \(\Phi(D)\le CD^\sigma\), and (B) holds because \(1+3\sigma<2(1-\sigma)\).

The third example in \cite[Section~8]{P3} has a heavy tail on few distances. It is covered by the next theorem, which does not need \eqref{eq:heavy}.

\begin{theorem}\label{thm:tail}
Suppose that there are distances \(D_1<D_2<\cdots\), constants \(c_0>0\) and \(A<\infty\), and a nondecreasing function \(g\ge0\) on \(\N\), such that for all large \(i\)
\begin{enumerate}[label=(\alph*)]
\item \(D_{i+1}\ge i^4D_i\);
\item \(J_{D_i}=e^{-g(i)}\), where \(c_0\sqrt i\le g(i)\le Ai\) and \(g(i+1)\le g(i)+A\);
\item there is an integer \(N_i\in[iD_i,D_{i+1}/4]\) with \(\Phi(N_i)\le i^Ae^{-g(i)}N_i\).
\end{enumerate}
Then \(0<\lambda_c<\infty\). If \(\theta(\lambda)>0\), then \(\theta(\lambda')>0\) for some \(\lambda'<\lambda\). In particular \(\theta(\lambda_c)=0\).
\end{theorem}

Condition (c) says that the mean number of edges that lead out of an interval of length \(N_i\) is, per point, at most \(2\lambda i^AJ_{D_i}\). For example, let \(J_n=2^{-i}\) at \(n=D_i=2^{2^i}\), and let \(J_n=n^{-2}\log\log n\), or \(J_n=0\), at the other large \(n\). Take \(N_i=iD_i\). The distances above \(N_i\) contribute at most \(2^{-i}+o(2^{-i})\) to \(\Phi(N_i)/N_i\), the distance \(D_i\) contributes \(2^{-i}/i\), and all others \(o(2^{-i})\). Here \(\sum_{n>N}J_n\) is of order \(1/\log N\). So for \(D<N\) the sum in (A) is at least \(cN/\log N\), and Theorem~\ref{thm:main} does not apply.

\subsection{The ideas}

Suppose that \(\theta=\theta(\lambda)>0\). For Theorem~\ref{thm:main} it is enough to find arbitrarily long intervals \(V\) that contain, with probability bounded below, a cluster of the graph induced on \(V\) with a positive proportion of the points of \(V\). Under \eqref{eq:heavy} this implies percolation for some \(\lambda'<\lambda\) \cite[Proposition~3.1]{P3}.

\emph{Localization.} Two points in the infinite cluster are connected, but the connection may leave a given interval \(V\). The mean number of the points of \(V\) that lie in a cluster of \(V\) with less than \(M\) points, which is joined to the complement of \(V\), is at most \(2\lambda M\Phi(|V|)\) (Lemma~\ref{lem:local}). So if \(\Phi(|V|)\) is at most a power of \(k\), then most points of the infinite cluster lie in clusters of \(V\) with at least \(M\) points, where \(|V|/M\) is a larger power of \(k\). Together with a bound of two-ghost type \cite{AKN,Hu} this shows that most blocks of some length \(n_0\) have most of their relevant points in one cluster of \(V\), where \(|V|/n_0\) is a power of \(k\). We need that the exceptional proportion is small. It is of order \((\log k)k^{-\eps}\) for a suitable scale, because at least \(ck^\eps\) scales can be used for a pigeonhole argument.

\emph{Large couplings.} If \(J_D=u/D\), where \(u\) is larger than every power of \(k\), then \(\Phi(|V|)\ge u\) for \(|V|\ge D\), and this bound for the points in small clusters is useless. In Section~\ref{sec:travel} we show that such a coupling is harmless if \(|V|/D\) is much larger than \(u^3\). A small cluster that leaves \(V\) by edges of length at most \(D\) has crossed a long interval with such edges. But in most places of this interval some cluster with at least \(Du^2k^8\) points has a positive density on the scale \(D\). The small cluster would have to pass all these places without being joined to the large clusters. By the bound of two-ghost type, the proportion of the points at which two different large clusters meet is of order \(1/(uk^4)\). The factor \(1/u\) makes up for the number of the edges of length \(D\), which is of order \(u\) per interval of length \(D\).

\emph{Levels.} It remains to join the blocks of length \(n_0\) in \(V\). We go through about \(C\log k\) levels, and at each level compare two neighbouring blocks of the same length. If \(n^2J_n\ge w\) at these lengths, a new layer of edges joins two large clusters of the two blocks, except with probability \(e^{-cw}\). In \cite[Theorem~1.3]{P3} the number of levels had to be at most of order \(\sqrt w\). If \(w\) grows more slowly than \(\log\log k\), then even the sum of the \(C\log k\) probabilities \(e^{-cw}\) is not small.

\emph{Chains.} Suppose that both halves of a block \(I_0\) are filled by one cluster each, but by different ones. Consider the block \(I_1\) of half the length around the common end point. Half of it belongs to one of these clusters and half to the other. So \(I_1\) is divided as well, and so is one of its halves or the block in its middle. In this way we get a chain \(I_0\supset I_1\supset\cdots\) of divided blocks. At each length one has to close all edges of a layer with about \(cw\) edges. The chain ends in two ways. Either it reaches the smallest length, after at least \(c\log k\) steps, and this costs \(e^{-cw\log k}\), which is tiny. Or it arrives at a block that was bad for another reason. The probability of that is bounded by the proportion of bad blocks at lower levels, which is small already, and there is still a factor \(e^{-cw}\) for each step. So a failure at one level only multiplies the proportion of bad blocks by a factor close to \(1\), and it does not create a new error (Sections~\ref{sec:chains} and~\ref{sec:level}). The difficulty is that being bad is an event for the final configuration, and so depends on the edges of all layers. This is resolved by a stopping argument for the information that remains when the layers along the chain are hidden. On a hierarchical lattice there is no block like \(I_1\) around the common end of two halves, and a failure cannot be passed on to smaller blocks. There the failures at all levels have to be summed, and under mild regularity the critical growth of the quantity that corresponds to \(n^2J_n\) is in fact \(\log\log n\), as Bäumler and Hutchcroft proved \cite[Theorem~1.1]{BH}.

\emph{Heavy tails.} For Theorem~\ref{thm:tail} intervals are not suitable. An interval of length \(D_i\) has far more points than needed, and to fill it one would have to use the other couplings. Instead we use the sets of points \(x_0+\sum_iv_iD_i\) with \(0\le v_i<W\), which have the structure of a cube, and the methods of \cite{P5} for couplings at the powers of two. Such a set is sparse, but it has enough points to be joined to its translates by the next distances \(D_j\) (Section~\ref{sec:tail}).

\subsection{What is left}\label{sec:left}

The conjecture remains open for irregular couplings without such pairs \((D,N)\), if they are not covered by \cite{Hu,P1,P3,P4,P5} or by Theorem~\ref{thm:tail}. Here the large couplings are too large, or they occur in every long stretch of scales. An example is \(J_n=n^{-1+\sigma}\) at \(n=2^{2^i}\), with \(\frac15\le\sigma<1\), and \(J_n=n^{-2}\log\log n\) elsewhere. In Theorem~\ref{thm:tail} this has a function \(g(i)\) that grows exponentially, so (b) fails. We do not attach a meaning to the value \(\frac15\).

It is not the slow growth of \(n^2J_n\) that limits the proof of Theorem~\ref{thm:main}. The limit is the pigeonhole argument, which gives an exceptional proportion of order \((\log k)/k\) at best. The recursion over the levels multiplies the errors by \(\exp(Cw^{-1/8})\) per level, where \(w\) is the minimum of \(\log k\) and of \(n^2J_n\) in the range of the levels, and the number of levels is at least of the order of the logarithm of the sum in (A). So this logarithm has to be much smaller than \(w^{1/8}\log k\), and we have stated the theorem for powers of \(\log N\) only.

An argument that uses only the mean proportion of bad blocks at the lowest level, and couplings of order \(w/n^2\), probably cannot go much further. We indicate this by an example, without a proof. Let \(2^m\) be a large multiple of \(w\), and let \(\mathcal B_0\) be a bad block in which all clusters are much smaller than \(|\mathcal B_0|/w\). Let \(\mathcal B_{j+1}\) consist of \(2^m\) intervals of length \(|\mathcal B_j|\). One of them, next to the middle, contains good blocks only, and the others are copies of \(\mathcal B_j\). Then the proportion of bad blocks in \(\mathcal B_j\) is \((1-2^{-m})^j\), which tends to \(0\). But the longest good interval in \(\mathcal B_j\) has only a proportion \(2^{-m}\) of the points. The mean number of edges between it and the good intervals of the next smaller length is of order \(2^{-m}w\), which is small. It is joined to some much shorter good intervals, but these have few points in total. So one expects that the largest cluster of \(\mathcal B_j\) has a proportion of order \(2^{-m}\) for every \(j\ge1\). The length of \(\mathcal B_j\) is \(2^{jm}|\mathcal B_0|\), so there are \(jm\) levels. Hence a proportion \(1/k\) of bad blocks at the lowest level could be fatal if the number of levels is much larger than \(w\log w\log k\). To go beyond this one has to know how the bad blocks are arranged, or to use larger couplings.

If \(\Phi(N)/\log N\) does not tend to infinity, the transition, if there is one, is discontinuous \cite[Corollary~1.2]{PJ}. We do not know whether \(\Phi(N)/\log N\to\infty\) implies \(\theta(\lambda_c)=0\) without \eqref{eq:heavy}. The proofs give no rate at which \(\theta(\lambda)\) tends to \(0\) as \(\lambda\downarrow\lambda_c\).

We have not found Theorems~\ref{thm:gaps}, \ref{thm:main} and~\ref{thm:tail}, or the examples after them, in the literature. On 24 December 2026 we searched arXiv, Zenodo, and the works listed in Semantic Scholar as citing \cite{BH} and in OpenAlex as citing \cite{Hu} and \cite{DGT}. We did not search zbMATH and MathSciNet.

\section{Inputs}\label{sec:inputs}

\subsection{Conventions}

Logarithms without a base are natural. Constants \(c,C>0\) may change from line to line. A \emph{kernel} is a sequence \(K=(K_d)_{d\ge1}\) with \(K_d\ge0\) and \(\sum_dK_d<\infty\). Let \(G_K\) be the random multigraph on \(\Z\) in which the pairs \(\{x,y\}\) carry independent Poisson numbers of edges with means \(K_{|x-y|}\). Its clusters are those of percolation with probabilities \(1-\exp(-K_{|x-y|})\), so \(\Pp_\lambda\) belongs to \(K=\lambda J\). If \(K=H+\Lambda\), then \(G_K\) is the union of independent graphs with kernels \(H\) and \(\Lambda\). For a set \(Y\subset\Z\), a \emph{cluster of} \(Y\) is a cluster of the graph induced on \(Y\). For an interval \(Y\), finite or \(Y=\Z\), let \(\cl_x^Y\) be the cluster of \(x\in Y\) in the graph induced by \(G_{\lambda J}\) on \(Y\). It \emph{leaves} \(Y\) if some edge joins it to a point outside \(Y\).

\subsection{Edges that lead out of an interval}

\begin{lemma}\label{lem:local}
Let \(M>0\). For a finite interval \(Y\)
\begin{equation}\label{eq:leave}
 \sum_{x\in Y}\Pp_\lambda\bigl(|\cl_x^Y|<M,\ \cl_x^Y\text{ leaves }Y\bigr)\le2\lambda M\Phi(|Y|) .
\end{equation}
For an integer \(m\ge1\)
\begin{equation}\label{eq:window}
 \Pp_\lambda\bigl(|\cl_0^{[-m,m]}|<M\le|\cl_0^\Z|\bigr)\le\frac{2\lambda M\Phi(m)}m .
\end{equation}
\end{lemma}

\begin{proof}
For \(y\in Y\) let \(\gamma(y)\) be the mean number of edges from \(y\) to the complement of \(Y\). These edges are independent of the graph on \(Y\). There are at most \(2\min(d,|Y|)\) pairs \(\{y,z\}\) with \(y\in Y\), \(z\notin Y\) and \(|y-z|=d\), so \(\sum_{y\in Y}\gamma(y)\le2\lambda\Phi(|Y|)\). The left side of \eqref{eq:leave} is at most
\[
 \E\sum_{x\in Y}\ind\{|\cl_x^Y|<M\}\sum_{y\in\cl_x^Y}\gamma(y)\le M\sum_{y\in Y}\gamma(y),
\]
because \(y\) lies in \(\cl_x^Y\) for \(|\cl_y^Y|\) points \(x\). For \eqref{eq:window} let \(Y=[1,m]\) and \(x\in Y\). Then \(Y\subset[x-m,x+m]\). If \(|\cl_x^{[x-m,x+m]}|<M\le|\cl_x^\Z|\), then \(|\cl_x^Y|<M\) and \(\cl_x^Y\ne\cl_x^\Z\), so \(\cl_x^Y\) leaves \(Y\). The probability of the first event does not depend on \(x\). We take the mean over \(x\in Y\) and use \eqref{eq:leave}.
\end{proof}

For \(L\ge4\) and \(n_1>0\) let \(\chi(x)=1\) if the cluster of \(x\) in the graph induced by \(G_{\lambda J}\) on \([x-L/4,x+L/4]\) has at least \(n_1\) points, and \(\chi(x)=0\) otherwise. This depends only on pairs of length at most \(L/2\). If \(|x-y|>L/2\), then \(\chi(x)\) and \(\chi(y)\) are independent. If \(\chi(x)=1\), then \(|\cl_x^\Z|\ge n_1\). By \eqref{eq:window} with \(m=\lfloor L/4\rfloor\ge L/8\)
\begin{equation}\label{eq:chi}
 \Pp_\lambda(\chi(0)=1)\ge\theta(\lambda)-\frac{16\lambda n_1\Phi(L)}L .
\end{equation}

\begin{proposition}[{\cite[Proposition~3.1]{P3}}]\label{prop:below}
Assume \eqref{eq:heavy}, and let \(\lambda,\eta>0\). Suppose that for infinitely many \(N\), with \(\Pp_\lambda\)-probability at least \(\eta\), some cluster of \([1,N]\) has at least \(\eta N\) points. Then \(\theta(\lambda')>0\) for some \(\lambda'<\lambda\).
\end{proposition}

\subsection{Two large clusters}

The next lemma is a version of the two-ghost inequality \cite[Theorem~3.1]{Hu} for an interval and for many distances at the same time. The proof is that of \cite[Lemma~2.2]{P4} for one distance, in the tradition of \cite{AKN}.

\begin{lemma}\label{lem:ghost}
Let \(K\) be a kernel, \(0\le E\le K\), \(p_d=1-\exp(-E_d)\), \(\kappa=\sum_dp_d\), and \(M>0\) with \(\kappa M\ge1\). Let \(Y\) be a finite interval, and let \(\cl_x\) be the cluster of \(x\) in the graph induced by \(G_K\) on \(Y\). Then
\[
 \sum_dp_d\sum_{x:\,x,x+d\in Y}\Pp\bigl(\cl_x\ne\cl_{x+d},\ |\cl_x|\ge M,\ |\cl_{x+d}|\ge M\bigr)\le11|Y|\Bigl(\frac\kappa M\Bigr)^{1/2}.
\]
\end{lemma}

\begin{proof}
We may assume that \(M\) is an integer and \(Y=[1,N]\). Let \(h=1/M\) and \(\varphi(t)=1-e^{-ht}\), so \(\varphi(t+t')=\varphi(t)+\varphi(t')-\varphi(t)\varphi(t')\). Write \(G_K\) as the union of independent graphs \(G_{K-E}\) and \(G_E\), and call a pair \emph{open} if it carries an edge of \(G_E\). A pair \(\{x,x+d\}\) is open with probability \(p_d\).

\emph{An identity.} For a cluster \(\cl\) of \(Y\) let \(\sigma(\cl)\) be the sum of \(\ind\{e\text{ is open}\}-p_d\), and \(t(\cl)\) the sum of \(p_d\), over all pairs \(e=\{x,x+d\}\subset Y\), \(d\ge1\), that meet \(\cl\). Then
\begin{equation}\label{eq:identity}
 \sum_dp_d\sum_{x=1}^{N-d}\E\bigl[\varphi(|\cl_x|)\varphi(|\cl_{x+d}|);\ \cl_x\ne\cl_{x+d}\bigr]=-\E\sum_{\cl}\sigma(\cl)\varphi(|\cl|),
\end{equation}
where the sum on the right is over the clusters of \(Y\). To see this, fix \(G_{K-E}\) and the state of all pairs except \(e=\{x,x+d\}\), and look at the contribution of \(e\) to the right side. If the ends of \(e\) are connected without the edges of \(G_E\) on \(e\), then \(\ind\{e\text{ is open}\}-p_d\) is multiplied by a factor that does not depend on the state of \(e\), and the mean is \(0\). Otherwise let \(t,t'\) be the sizes of the two clusters if \(e\) is closed. The mean contribution of \(e\) to the last sum is \(p_d(1-p_d)[\varphi(t+t')-\varphi(t)-\varphi(t')]=-p_d(1-p_d)\varphi(t)\varphi(t')\), and \(1-p_d\) is the probability that \(e\) is closed, so that \(\cl_x\ne\cl_{x+d}\).

\emph{The bound.} Fix \(x\in Y\), and let \(\cl=\cl_x\), \(\sigma=\sigma(\cl)\), \(t=t(\cl)\). Reveal \(G_{K-E}\) first, and then explore \(\cl\) by revealing one after the other the states of the pairs that meet the part found so far. In this way the states of all pairs that meet \(\cl\) are revealed, and each is independent of the past. For \(|\nu|\le1\) we have \(\E\exp(\nu(\ind\{e\text{ is open}\}-p_d))\le\exp(p_d\nu^2)\), so \(\E\exp(\pm\nu\sigma-\nu^2t)\le1\) for \(0<\nu\le1\). Since \(y\le e^y\),
\[
 \nu|\sigma|\le\nu^2t+e^{\nu\sigma-\nu^2t}+e^{-\nu\sigma-\nu^2t}.
\]
Let \(u=\varphi(|\cl|)/|\cl|\). Then \(u\le h\), and \(ut\le2\kappa\), since \(t\le2\kappa|\cl|\). With \(\nu=(h/\kappa)^{1/2}\le1\) this gives \(\E|\sigma|u\le2\kappa\nu+2h/\nu=4(\kappa h)^{1/2}\). The right side of \eqref{eq:identity} is the sum over \(x\in Y\) of \(-\E[\sigma(\cl_x)\varphi(|\cl_x|)/|\cl_x|]\), so it is at most \(4N(\kappa h)^{1/2}\). If a cluster has at least \(M\) points, then \(\varphi\ge1-1/e\) for its size. As \(4(1-1/e)^{-2}<11\), the lemma follows.
\end{proof}

\section{Small clusters rarely cross a long interval}\label{sec:travel}

In Sections~\ref{sec:travel}--\ref{sec:level} we prove Theorem~\ref{thm:main}. Let \(\theta=\theta(\lambda)>0\). Let \(D_*\) be a power of two, which will be chosen in the proof of Proposition~\ref{prop:travel} and depends on \(\lambda,J,\theta\) only. Let \((D,N)\) be a pair as in the theorem, with large \(N\). We replace \(N\) by the largest power of two \(2^k\le N\), and \(D\) by the least power of two that is at least \(D\) and \(D_*\). Since \(\Phi(2D)\le2\Phi(D)\), \(D\,\Phi(D)^3\ge\Phi(1)^3>0\) and \(D_*\) is fixed, \(D\,\Phi(D)^3\) grows by at most a constant factor. So (A) and (B) remain true with a larger \(C_0\) and a smaller \(\eps\). So we may assume that \(C_0\ge1\) is an integer, \(0<\eps<1\), \(D\ge D_*\) is a power of two, and
\begin{equation}\label{eq:AB}
 \sum_{n>D}\min(n,2^k)J_n\le k^{C_0},\qquad 2^k\ge D\,\Phi(D)^3\,2^{k^\eps},
\end{equation}
for infinitely many \(k\), with \(D\) depending on \(k\). In the following \(k\) is one of these, as large as needed. Constants \(c,C>0\) depend on \(\lambda,J,C_0,\eps,\theta\) only. The same is true of all lower bounds for \(k\). In particular they do not depend on \(D\), which may grow with \(k\). Let
\[
 U=\Phi(D)+k^{C_0} .
\]
Then \(U\ge1\), and \(\Phi(m)\le U\) for \(m\le2^k\).

\begin{proposition}\label{prop:travel}
Let \(Y\) be an interval whose length is a power of two with \(DU^3k^{12}\le|Y|\le2^k\), and let \(M'\le|Y|k^{-C_0-4}\). Then
\[
 \sum_x\Pp_\lambda\bigl(|\cl_x^Y|<M',\ \cl_x^Y\text{ leaves }Y\bigr)\le Ck^{-4}|Y|,
\]
where the sum is over the \(x\) in the middle half of \(Y\).
\end{proposition}

By \eqref{eq:leave} this holds with \(\Phi(|Y|)k^{-C_0-4}\) in place of \(k^{-4}\). The point is that \(\Phi(D)\), and so \(\Phi(|Y|)\), may be larger than every power of \(k\).

\begin{proof}
The event becomes larger if \(M'\) does, so let \(M'=|Y|k^{-C_0-4}\). In this proof clusters are clusters of \(Y\), unless we say otherwise, and \(X=|Y|/4\). Edges of length at most \(D\) are \emph{short}, and all others are \emph{long}. By \eqref{eq:AB}, \(\sum_{D<d\le|Y|}dJ_d\le k^{C_0}\).

\emph{Constants.} Let \(\delta_1=\theta/20000\) and \(\zeta=\theta/64\). Fix \(m_0\) with \(\Pp_\lambda(m_0\le|\cl_0^\Z|<\infty)\le\delta_1\). Let \(\chi_0(x)=1\) if \(|\cl_x^{[x-L_0,x+L_0]}|\ge m_0\), and \(\chi_0(x)=0\) otherwise, where \(L_0\) is so large that \(\vartheta_0=\Pp_\lambda(\chi_0(0)=1)\ge\theta/2\). Let \(A_1\ge2\lambda/\delta_1\) be an integer. Then we choose \(D_*\ge\max(2L_0+2,\,2/\zeta)\), depending on these numbers, such that \(d^2J_d\ge1\) for \(d\ge\zeta D_*/2\), and such that \eqref{eq:dense} below holds. Let
\[
 M_0=DU^2k^8 .
\]

\emph{Dusty blocks.} Divide \(Y\) into intervals \(Q_i\) of length \(D\). We call \(Q_i\) \emph{dusty} if no cluster \(T\) satisfies \(|T|\ge M_0\) and \(|T\cap Q_i|\ge2\zeta D\). We claim that
\begin{equation}\label{eq:dusty}
 \Pp_\lambda\bigl(\text{more than }|Y|/(100D)\text{ of the }Q_i\text{ are dusty}\bigr)\le Ck^{-4}.
\end{equation}
Let \(S\) be the set of the \(y\in Y\) with \(\chi_0(y)=1\) and \(|\cl_y^Y|<M_0\), and \(B\) the set of the \(y\in Y\) with \(|\cl_y^Y|\ge M_0\). For a dusty \(Q_i\) at least one of the following holds.
\begin{enumerate}[label=(\arabic*)]
\item \(Q_i\) contains less than \(\vartheta_0D/2\) points with \(\chi_0=1\).
\item \(|S\cap Q_i|\ge\vartheta_0D/4\).
\item \(|B\cap Q_i|\ge\vartheta_0D/4\), and \(Q_i\) is dusty.
\end{enumerate}

(1) If \(D_*\) is large, then for \(D\ge D_*\)
\begin{equation}\label{eq:dense}
 \Pp_\lambda\bigl((1)\text{ holds for }Q_i\bigr)\le\tfrac1{1000},
\end{equation}
and these events are independent for blocks that are not neighbours. So (1) holds for more than \(|Y|/(400D)\) blocks with probability at most \(2\exp(-c|Y|/D)\).

(2) This holds for at most \(4|S|/(\vartheta_0D)\) blocks. Let \(Z=\lceil A_1M_0U\rceil\). Let \(S'\supset S\) be the set of the \(y\in Y\) with \(\chi_0(y)=1\) and \(|\cl_y^{I}|<M_0\), where \(I=Y\cap[y-Z,y+Z]\). Let \(y\) have distance more than \(Z\) from the complement of \(Y\). If \(y\in S'\), then \(m_0\le|\cl_y^\Z|<M_0\), or \(|\cl_y^{[y-Z,y+Z]}|<M_0\le|\cl_y^\Z|\). Since \(D\le Z\le2^k\), \eqref{eq:window} shows that the probability is at most \(\delta_1+2\lambda M_0U/Z\le2\delta_1\). As \(Z\le C|Y|k^{-4}\), we get \(\E|S'|\le3\delta_1|Y|\). The events \(y\in S'\) are independent for points with mutual distances more than \(2Z\). So Hoeffding's inequality in the classes modulo \(2Z+1\), and convexity, give \(\Pp_\lambda(|S'|>4\delta_1|Y|)\le\exp(-c|Y|/Z)\le\exp(-ck^4)\). If \(|S'|\le4\delta_1|Y|\), then (2) holds for at most \(16\delta_1|Y|/(\vartheta_0D)\le|Y|/(400D)\) blocks, since \(\vartheta_0\ge10000\,\delta_1\).

(3) Every cluster with at least \(M_0\) points has less than \(2\zeta D\) points in \(Q_i\). We have \(\vartheta_0/4\ge8\zeta\). So for each \(z\in B\cap Q_i\) there are at least \(8\zeta D-2\zeta D-(\zeta D+1)\ge\zeta D/2\) points \(z'\in B\cap Q_i\) in other clusters with \(|z-z'|\ge\zeta D/2\). Hence \(Q_i\) contains at least \(cD^2\) pairs \(\{z,z'\}\) with \(\zeta D/2\le|z-z'|\le D\) in different clusters with at least \(M_0\) points each. We apply Lemma~\ref{lem:ghost} to \(K=\lambda J\), \(M=M_0/2\), and \(E_d=\lambda/(4D^2)\) for \(\zeta D/2\le d\le2D\), \(E_d=0\) for all other \(d\). Then \(E\le\lambda J\), since \(d^2J_d\ge1\) for \(d\ge\zeta D_*/2\). The \(p_d\) are of order \(D^{-2}\) and \(\kappa\) is of order \(D^{-1}\), so \(\kappa M\ge cU^2k^8\ge1\). We get
\begin{equation}\label{eq:meet}
 \sum_{\zeta D/2\le d\le2D}\E\bigl|\bigl\{x:\ x,x+d\in Y,\ \cl_x^Y\ne\cl_{x+d}^Y,\ |\cl_x^Y|,|\cl_{x+d}^Y|\ge\tfrac{M_0}2\bigr\}\bigr|\le C|Y|D\Bigl(\frac D{M_0}\Bigr)^{1/2}=\frac{C|Y|D}{Uk^4}.
\end{equation}
So the mean number of blocks with (3) is at most \(Ck^{-4}|Y|/D\). By Markov's inequality this proves \eqref{eq:dusty}.

\emph{Contacts between large clusters.} Call \(y\in Q_i\) a \emph{contact} if \(|\cl_y^Y|\ge M_0\), and some cluster \(T\ne\cl_y^Y\) satisfies \(|T|\ge M_0\) and \(|T\cap Q_i|\ge2\zeta D\). Let \(s(y)\) be the sum of the lengths of all short edges in \(Y\) that have an end in \(y\). We claim that
\begin{equation}\label{eq:contact}
 \E\sum_{y\text{ contact}}s(y)\le Ck^{-4}|Y| .
\end{equation}
Let \(e=\{y,y'\}\subset Y\) and \(|y-y'|=d\le D\). The number of edges on \(e\) is a Poisson variable, so the mean of this number, restricted to the event that \(y\) is a contact, is \(\lambda J_d\) times the probability that \(y\) is a contact after one edge on \(e\) has been added to the graph. Suppose that this is the case, with a cluster \(T\) as above. The cluster of \(y\) after the addition is the union of \(\cl_y^Y\) and \(\cl_{y'}^Y\), so one of these has at least \(M_0/2\) points. \(T\) is a cluster of the original graph and different from both. Hence \(z=y\) or \(z=y'\) has the property that \(|\cl_z^Y|\ge M_0/2\), and that some other cluster with at least \(M_0/2\) points has at least \(2\zeta D\) points at distance at most \(2D\) from \(z\). At least \(\zeta D/2\) of these points have distance at least \(\zeta D/2\) from \(z\). So by \eqref{eq:meet} the mean number of all \(z\in Y\) with this property is at most \(C|Y|/(Uk^4)\). Hence the left side of \eqref{eq:contact} is at most
\[
 4\sum_{d\le D}d\,\lambda J_d\cdot\frac{C|Y|}{Uk^4}\le\frac{C\,\Phi(D)|Y|}{Uk^4}\le Ck^{-4}|Y| .
\]

\emph{Clusters that leave \(Y\).} Let \(x\) be in the middle half of \(Y\), and suppose that \(T=\cl_x^Y\) leaves \(Y\) and \(|T|<M'\). We distinguish five cases, and show that the mean number of the \(x\) in each case is at most \(Ck^{-4}|Y|\).

\emph{Case 1: \(T\) is joined to the complement of \(Y\) by a long edge.} As in the proof of \eqref{eq:leave}, the mean number of these \(x\) is at most \(2\lambda M'\sum_{d>D}\min(d,|Y|)J_d\le2\lambda M'k^{C_0}\).

\emph{Case 2: the sum of the lengths of the long edges in \(T\) is more than \(X/4\).} A cluster \(T\) with \(|T|<M'\) contains less than \(M'\) points \(x\). So the mean number of these \(x\) is at most \(4M'/X\) times the mean sum of the lengths of all long edges in \(Y\), which is at most \(|Y|\lambda k^{C_0}\).

In all other cases \(T\) contains a point at distance at most \(D\) from the complement of \(Y\), and a path from \(x\) to this point. The edges of the path, seen as intervals in \(\R\), cover the interval between the two points, whose length is at least \(X-D-1\). The long edges cover at most \(X/4\). So the set \(\mathcal A\) of the real numbers between the two points that are covered by short edges in \(T\) has measure at least \(0.7X\).

\emph{Case 3: also \(|T|<M_0\).} The sum of the lengths of the short edges in \(T\) is at least \(0.7X\). So the mean number of these \(x\) is at most \(2M_0/X\) times \(|Y|\lambda\Phi(D)\), and this is at most \(CM_0U=CDU^3k^8\le Ck^{-4}|Y|\).

\emph{Case 4: more than \(|Y|/(100D)\) of the \(Q_i\) are dusty.} We use \eqref{eq:dusty}.

\emph{Case 5: \(M_0\le|T|<M'\), and at most \(|Y|/(100D)\) of the \(Q_i\) are dusty.} For the block \(Q_j=\{z+1,\dots,z+D\}\) we also write \(Q_j\) for the real interval \([z+1,z+D+1)\). We remove from \(\mathcal A\) all \(Q_j\) for which one of \(Q_{j-1},Q_j,Q_{j+1}\) is dusty or contains at least \(2\zeta D\) points of \(T\). Their total length is at most \(3|Y|/100+3M'/(2\zeta)\le0.13X\) for large \(k\). Let \(p\) be a point of \(\mathcal A\) that remains, in \(Q_j\), say. It is covered by a short edge \(\{y,y'\}\) in \(T\), and \(y,y'\in Q_{j-1}\cup Q_j\cup Q_{j+1}\). Let \(Q_i\) be the block that contains \(y\). It is not dusty, so there is a cluster \(T'\) with \(|T'|\ge M_0\) and \(|T'\cap Q_i|\ge2\zeta D>|T\cap Q_i|\). Hence \(T'\ne T\), and \(y\) is a contact. It follows that the sum of \(s(y)\) over the contacts \(y\in T\) is at least \(X/2\). So the mean number of these \(x\) is at most
\[
 \E\sum_{T:\,|T|<M'}|T|\,\frac2X\sum_{y\in T\text{ contact}}s(y)\le\frac{2M'}X\,\E\sum_{y\text{ contact}}s(y),
\]
and we use \eqref{eq:contact}.
\end{proof}

\begin{corollary}\label{cor:travel}
Let \(|Y|\) and \(M'\) be as in Proposition~\ref{prop:travel}, and let \(I\supset[x-|Y|,x+|Y|]\) be an interval. Then
\[
 \Pp_\lambda\bigl(|\cl_x^I|<M'\le|\cl_x^\Z|\bigr)\le Ck^{-4}.
\]
\end{corollary}

\begin{proof}
Let \(Y'\) be a translate of \(Y\) that has \(x\) in its middle half. Then \(Y'\subset I\). If \(|\cl_x^I|<M'\le|\cl_x^\Z|\), then \(|\cl_x^{Y'}|<M'\) and \(\cl_x^{Y'}\ne\cl_x^\Z\), so \(\cl_x^{Y'}\) leaves \(Y'\). We take the mean over these translates and use Proposition~\ref{prop:travel}.
\end{proof}

\section{The scale and the lowest level}\label{sec:base}

\subsection{Parameters}

Let \(q=\lceil(C_0+8)\log_2k\rceil\), and for an integer \(s\)
\[
 L=2^s,\qquad n_1=2^{s-q},\qquad M=2^{s+4q},\qquad V=[1,2^{s+8q}].
\]
We consider the integers \(s\) with \(2^{s-3}\ge DU^3k^{12}\) and \(s+8q\le k\). As \(\Phi(D)\ge\Phi(1)>0\), we have \(U\le Ck^{C_0}\Phi(D)\). So by \eqref{eq:AB} there are at least \(\frac12k^\eps\) such \(s\). Let \(\rho(s)=\Pp_\lambda(n_1\le|\cl_0^\Z|<M)\). Each value of \(|\cl_0^\Z|\) lies in \([n_1,M)\) for at most \(5q+1\) integers \(s\). So there is an \(s\) with
\begin{equation}\label{eq:rho}
 \rho:=\rho(s)\le C\,\frac{\log k}{k^\eps} .
\end{equation}
Fix it. As \(U\ge k^{C_0}\), \(L\to\infty\) for \(k\to\infty\). Let
\[
 w=\min\bigl(\log k,\ \inf\{d^2J_d:d\ge L\}\bigr).
\]
By \eqref{eq:heavy}, \(w\to\infty\) as \(k\to\infty\), and we may assume that \(w\ge1\). Let \(\chi\) be as in Section~\ref{sec:inputs}, for these \(L\) and \(n_1\), and
\[
 F=\{x\in\Z:\chi(x)=1\},\qquad\vartheta=\Pp_\lambda(\chi(0)=1).
\]
We use Corollary~\ref{cor:travel} with \(|Y|=L/4\) and \(M'=n_1\le|Y|k^{-C_0-4}\). It gives
\[
 \vartheta\ge\Pp_\lambda(|\cl_0^\Z|\ge n_1)-Ck^{-4}\ge\theta/2 .
\]

An interval \(I\) is \emph{regular} if \(\bigl||F\cap I|-\vartheta|I|\bigr|\le\vartheta|I|/100\). For \(x\) in one class modulo \(L\) the \(\chi(x)\) are independent. So Hoeffding's inequality in each class and the convexity of the exponential function give
\begin{equation}\label{eq:regular}
 \Pp(I\text{ is not regular})\le2\exp(-c2^q)\qquad\text{if }|I|\ge2^{q-2}L .
\end{equation}
\emph{Blocks} are intervals \(I\subset V\) with \(|I|=2^i\), \(s+q\le i\le s+8q-1\), in any position.

\subsection{Few pairs in different clusters}

From now on \(G\) is the graph induced by \(G_{\lambda J}\) on \(V\), and \emph{clusters}, without further specification, are clusters of \(G\).

\emph{Small clusters.} Let \(x\in V\) have distance more than \(2^{s+6q}\) from the complement of \(V\). We use Corollary~\ref{cor:travel} with \(I=V\), \(|Y|=2^{s+6q}\) and \(M'=M\le|Y|k^{-C_0-4}\). If \(\chi(x)=1\) and \(|\cl_x^V|<M\), then \(n_1\le|\cl_x^\Z|<M\), or \(|\cl_x^V|<M\le|\cl_x^\Z|\). The other \(x\in V\) are a proportion of at most \(2\cdot2^{-2q}\). So the mean number of the \(x\in F\cap V\) with \(|\cl_x^V|<M\) is at most
\begin{equation}\label{eq:small}
 \bigl(\rho+Ck^{-4}+2\cdot2^{-2q}\bigr)|V|\le C\,\frac{\log k}{k^\eps}\,|V| .
\end{equation}

\emph{Two large clusters.} Let \(n=2^i\), \(s+q\le i\le s+2q\). We apply Lemma~\ref{lem:ghost} to \(K=\lambda J\), \(Y=V\), and \(E_d=\lambda w/(9n^2)\) for \(n\le d\le3n\), \(E_d=0\) for all other \(d\). Then \(E\le\lambda J\), \(p_d\) is between \(cw/n^2\) and \(Cw/n^2\), and \(\kappa\) is between \(cw/n\) and \(Cw/n\). So \(\kappa M\ge cw2^{2q}\ge1\), and the mean number of the pairs \(\{x,x+d\}\subset V\) with \(n\le d\le3n\), in different clusters with at least \(M\) points each, is at most
\begin{equation}\label{eq:two}
 C|V|\,n\Bigl(\frac n{wM}\Bigr)^{1/2}\le C2^{-q}n|V| .
\end{equation}

By \eqref{eq:small} and \eqref{eq:two} the mean number of pairs \(\{x,x+d\}\subset V\) with \(n\le d\le3n\) and \(x,x+d\in F\) in different clusters is at most
\begin{equation}\label{eq:pairs}
 C\,\frac{\log k}{k^\eps}\,n|V|\qquad(n=2^i,\ s+q\le i\le s+2q).
\end{equation}

\subsection{The missing proportion}

For an interval \(I\subset V\) let \(T(I)\) be a cluster with the largest \(|T\cap F\cap I|\), chosen by a fixed rule, and
\[
 \ell(I)=\frac{|(F\cap I)\setminus T(I)|}{|I|}.
\]
For \(s+q\le i\le s+8q-1\) let \(\ell_i\) be the mean of \(\E\ell(I)\) over all blocks \(I\) with \(|I|=2^i\).

\begin{lemma}\label{lem:base}
\(\ell_i\le C(\log k)k^{-\eps}\) for \(s+q\le i\le s+2q\).
\end{lemma}

\begin{proof}
Let \(|I|=n=2^i\), and let \(I^+\) be one of \(I+2n\), \(I-2n\), such that \(I^+\subset V\). Let \(u\) be the number of \((x,x')\in(F\cap I)^2\) in different clusters, and \(u^+\) the number of such \((x,y)\in(F\cap I)\times(F\cap I^+)\). Then
\[
 u\ge|F\cap I|\bigl(|F\cap I|-|T(I)\cap F\cap I|\bigr)=|F\cap I|\,n\,\ell(I).
\]
If \(x,x'\) are in different clusters, then every \(y\in F\cap I^+\) is in another cluster than \(x\) or in another cluster than \(x'\). So \(u|F\cap I^+|\le2nu^+\). If \(I\) and \(I^+\) are regular, we get \(\ell(I)\le Cu^+/n^2\). The distances of the pairs counted in \(u^+\) lie in \([n,3n]\), and each pair is counted for at most \(2n\) blocks \(I\). There are at least \(|V|/2\) blocks of length \(n\). So the claim follows from \eqref{eq:pairs} and \eqref{eq:regular}.
\end{proof}

\section{Chains of nested blocks}\label{sec:chains}

We keep the notation of Section~\ref{sec:base}. In this section and the next, ``\(k\) is large'' and ``\(\beta\) is large'' refer to bounds that do not depend on the block \(P\), its level \(i\) and the length \(a\) of a chain. The bounds for \(\beta\) depend on \(\theta\) only. Let
\[
 \delta=\frac1{25},\qquad\kappa_0=\frac{64}{(\delta\theta)^2},\qquad\eta=\frac{\delta\theta e^{-\kappa_0}}{16},\qquad\beta=\frac38\lambda w .
\]
A block \(I\) is \emph{good} if some cluster contains at least \((1-\eta)|F\cap I|\) points of \(F\cap I\), and \emph{bad} otherwise. If \(I\) is bad and regular, then \(\ell(I)\ge\eta\vartheta/2\). Let \(b_i\) be the mean of \(\Pp(I\text{ is bad and regular})\) over the blocks with \(|I|=2^i\). Then
\begin{equation}\label{eq:bad}
 b_i\le C\ell_i .
\end{equation}

\subsection{Divided blocks}

For an interval \(I\) of even length let \(I^l\) and \(I^r\) be its left and right half, and let \(I^m\) be the interval of length \(|I|/2\) in the middle of \(I\), which consists of the right half of \(I^l\) and the left half of \(I^r\). Let \(S\subset F\cap V\) be a union of sets \(T\cap F\), where \(T\) is a cluster. We say that \(S\) \emph{divides} \(I\) if
\[
 |S\cap I|\ge\delta\vartheta|I|\qquad\text{and}\qquad|(F\cap I)\setminus S|\ge\delta\vartheta|I| .
\]

\begin{lemma}\label{lem:divide}
Let \(I\), its halves and the halves of these be regular. If \(S\) divides \(I\), then it divides \(I^l\), \(I^r\) or \(I^m\).
\end{lemma}

\begin{proof}
Suppose that \(S\) does not divide \(I^l\) and \(I^r\). Then in each of them \(S\) or \(F\setminus S\) has less than \(\delta\vartheta|I|/2\) points. Since \(S\) divides \(I\), it is not \(S\) in both, and not \(F\setminus S\) in both. By symmetry we may assume that \(|S\cap I^l|<\delta\vartheta|I|/2\) and \(|(F\cap I^r)\setminus S|<\delta\vartheta|I|/2\). The left half of \(I^r\) lies in \(I^m\) and contains at least \(0.99\,\vartheta|I|/4\) points of \(F\). So \(|S\cap I^m|\ge(0.2475-0.02)\vartheta|I|\ge\delta\vartheta|I^m|\). In the same way, the right half of \(I^l\) gives \(|(F\cap I^m)\setminus S|\ge\delta\vartheta|I^m|\).
\end{proof}

Let \(P\) be a block with \(|P|=2^{i+1}\), \(s+2q\le i\le s+8q-2\), and let \(\Gamma=i+1-(s+q)\ge q+1\). A \emph{chain} of length \(a\), \(1\le a\le\Gamma\), is a sequence
\[
 \ch=(I_0,\dots,I_{a-1}),\qquad I_0=P,\qquad I_{b+1}\in\{I_b^l,I_b^r,I_b^m\}.
\]
There are \(3^{a-1}\) chains of length \(a\). Let \(n_b=|I_b|=2^{i+1-b}\), and let \(\hf(\ch)\) be the family of the \(2a\) halves of \(I_0,\dots,I_{a-1}\). They are blocks, since their lengths are at least \(2^{s+q}\).

Let \(\Reg(P)\) be the event that all intervals in chains that start at \(P\), their halves and the halves of these are regular. These are at most \(2^{Cq}\) intervals with at least \(2^{q-1}L\) points. So by \eqref{eq:regular}
\begin{equation}\label{eq:omega}
 \Pp(\Reg(P)^c)\le\omega:=2^{Cq}\exp(-c2^q)\le k^{-2}.
\end{equation}

\subsection{Layers along a chain}

For \(L\le d\le|V|\) we have \(\lambda J_d\ge\lambda w/d^2\). Let \(\ch\) be a chain of length \(a\), and let \(x,y\in V\) with \(|x-y|=d\ge L\). The intervals \(I_b\) that contain \(x\) and \(y\) have \(n_b>d\), and the \(n_b\) are different powers of two. So
\begin{equation}\label{eq:layers}
 \sum_{b<a:\,x,y\in I_b}\frac\beta{n_b^2}\le\frac43\,\frac\beta{d^2}=\frac{\lambda w}{2d^2}\le\lambda J_d .
\end{equation}
Give each edge of \(G\) an independent \emph{mark}, uniformly distributed on \([0,1]\). For \(b<a\) let \(\Lambda_b\) be the set of all edges of \(G\) on pairs \(\{x,y\}\subset I_b\) with \(|x-y|=d\ge L\) whose mark lies in
\[
 \Bigl[\ \sum_{b'<b}\frac\beta{n_{b'}^2\lambda J_d}\ ,\ \sum_{b'\le b}\frac\beta{n_{b'}^2\lambda J_d}\ \Bigr).
\]
As \(I_b\subset I_{b'}\) for \(b'<b\), these intervals lie in \([0,1]\) by \eqref{eq:layers}. So the numbers of edges of \(\Lambda_b\) on the pairs \(\{x,y\}\subset I_b\), \(|x-y|\ge L\), are independent Poisson variables with mean \(\beta/n_b^2\). The sets \(\Lambda_0,\dots,\Lambda_{a-1}\) are independent of each other and of the edges of \(G\) that are in none of them. The ends of the interval of marks depend on \(|P|\), \(b\) and \(d\) only. So \(\Lambda_b\) depends on the chain only through \(I_b\).

The set \(F\) depends on edges of length at most \(L/2\) only, so it is independent of the layers. Call an edge of \(\Lambda_0\cup\dots\cup\Lambda_{a-1}\) \emph{hidden} if both its ends are in \(F\). Let \(\HH(\ch)\) be the \(\sigma\)-algebra generated by \(F\) and by all edges of \(G\) that are not hidden, with their marks. Given \(\HH(\ch)\), the numbers of hidden edges of \(\Lambda_b\) on the pairs \(\{x,y\}\subset F\cap I_b\), \(|x-y|\ge L\), \(b<a\), are independent Poisson variables with mean \(\beta/n_b^2\). If \(\ch'\) is the chain \((I_0,\dots,I_{a-2})\), then
\begin{equation}\label{eq:nested}
 \HH(\ch)\subset\HH(\ch'),
\end{equation}
because an edge that is hidden for \(\ch'\) is hidden for \(\ch\), and the marks tell which of the other edges are hidden for \(\ch\). So a longer chain hides more, and an event in \(\HH(\ch)\) can already be seen in \(\HH(\ch')\). The event \(\Reg(P)\) belongs to all \(\HH(\ch)\).

The clusters of the graph on \(V\) whose edges are the edges of \(G\) that are not hidden are called the \emph{pieces} of \(\ch\). The clusters of \(G\) arise from the pieces if they are joined by the hidden edges.

\subsection{A set that divides all blocks of a chain}

\begin{lemma}\label{lem:chain}
There are \(c_3>0\) and \(\beta_1<\infty\), depending on \(\theta\) only, such that the following holds if \(\beta\ge\beta_1\) and \(k\) is large. Let \(\ch=(I_0,\dots,I_{a-1})\) be a chain. If \(\Reg(P)\) occurs and \(\Pp(I\text{ is bad}\mid\HH(\ch))<\frac12\) for all \(I\in\hf(\ch)\), then
\[
 \Pp\bigl(\text{some }S\text{ divides all of }I_0,\dots,I_{a-1}\bigm|\HH(\ch)\bigr)\le e^{-c_3\beta a}.
\]
\end{lemma}

\begin{proof}
We argue conditionally on \(\HH(\ch)\), on the event in the lemma. For a piece \(\pi\) let
\[
 m_b(\pi)=\frac{|\pi\cap F\cap I_b|}{n_b},\qquad m(\pi)=\sum_{b<a}m_b(\pi),\qquad\text{so}\quad\sum_\pi m(\pi)\le a .
\]
The mean number of hidden edges between \(\pi\) and all other pieces is at most \(\beta\sum_bm_b(\pi)|F\cap I_b|/n_b\le\beta m(\pi)\). Between \(\pi\) and \(\pi'\ne\pi\) it is at most \(\beta\sum_bm_b(\pi)m_b(\pi')\le\beta m(\pi)m(\pi')\). We call \(\pi\) \emph{light} if \(\beta m(\pi)\le\kappa_0\), and \emph{heavy} otherwise. There are at most \(a\beta/\kappa_0\) heavy pieces.

\emph{Light pieces.} We show that the light pieces together have at most \(\delta\vartheta n_b/2\) points in \(F\cap I_b\), for every \(b<a\). Let \(I\) be a half of \(I_b\). For light \(\pi\) let \(x_\pi=|\pi\cap F\cap I|/|I|\le2m_b(\pi)\le2\kappa_0/\beta\). Let \(\xi=\sum_\pi x_\pi\) over the light pieces, and let \(Z\) be the same sum over those light pieces that no hidden edge joins to another piece. Such a piece is a cluster of \(G\). The probability \(p_\pi\) that no hidden edge joins \(\pi\) to another piece is at least \(e^{-\kappa_0}\), so \(\E(Z\mid\HH(\ch))\ge e^{-\kappa_0}\xi\). For light \(\pi\ne\pi'\) the probability that this holds for both is at most \(p_\pi p_{\pi'}\exp(\kappa_0^2/\beta)\), because only the hidden edges between \(\pi\) and \(\pi'\) are counted twice. So for \(\beta\ge\kappa_0^2\)
\[
 \Var(Z\mid\HH(\ch))\le\frac{2\kappa_0}\beta\,\E(Z\mid\HH(\ch))+\frac{2\kappa_0^2}\beta\,\E(Z\mid\HH(\ch))^2 .
\]
If \(I\) is good, then some cluster \(T\) contains at least \((1-\eta)|F\cap I|\ge\vartheta|I|/2\) points of \(F\cap I\). For large \(\beta\) it is not one of the pieces counted in \(Z\), since \(x_\pi\le2\kappa_0/\beta\). So \(Z\le\eta\) if \(I\) is good, and this has conditional probability more than \(\frac12\). If we had \(\E(Z\mid\HH(\ch))\ge4\eta\), then by Chebyshev's inequality the conditional probability of \(Z\le2\eta\) would be at most
\[
 \frac{4\Var(Z\mid\HH(\ch))}{\E(Z\mid\HH(\ch))^2}\le\frac{2\kappa_0}{\beta\eta}+\frac{8\kappa_0^2}\beta<\frac12
\]
for large \(\beta\). So \(\E(Z\mid\HH(\ch))<4\eta\) and \(\xi\le4\eta e^{\kappa_0}=\delta\theta/4\le\delta\vartheta/2\). This holds for both halves \(I\) of \(I_b\), which proves the claim.

\emph{Heavy pieces.} Suppose that \(S\) divides \(I_0,\dots,I_{a-1}\). A piece \(\pi\) lies in one cluster, so \(\pi\cap F\subset S\) or \(\pi\cap S=\emptyset\). Let \(\mathcal S\) be the set of the heavy pieces with \(\emptyset\ne\pi\cap F\subset S\), and \(\mathcal S'\) the set of all other heavy pieces. No hidden edge joins a piece in \(\mathcal S\) to a piece in \(\mathcal S'\). By the first part the pieces in \(\mathcal S\) have together at least \(\delta\vartheta n_b/2\) points in \(F\cap I_b\), and so have those in \(\mathcal S'\), for every \(b<a\). There are at most \(2Ln_b\) pairs of points of \(I_b\) at distance less than \(L\). So the mean number of hidden edges of \(\Lambda_b\) between \(\mathcal S\) and \(\mathcal S'\) is at least
\[
 \frac\beta{n_b^2}\Bigl(\frac{(\delta\vartheta n_b)^2}4-2Ln_b\Bigr)\ge\frac{\beta(\delta\vartheta)^2}8\ge\frac{\beta(\delta\theta)^2}{32},
\]
because \(L/n_b\le2^{-q}\) is small. Hence for a given set \(\mathcal S\) with these properties the probability that no hidden edge joins \(\mathcal S\) to \(\mathcal S'\) is at most \(\exp(-a\beta(\delta\theta)^2/32)\). There are at most \(2^{a\beta/\kappa_0}=\exp(a\beta(\log2)(\delta\theta)^2/64)\) sets \(\mathcal S\) of heavy pieces. So the lemma holds with \(c_3=(2-\log2)(\delta\theta)^2/64\).
\end{proof}

\section{From one level to the next}\label{sec:level}

Let \(P\) be a block with \(|P|=n=2^{i+1}\) as in Section~\ref{sec:chains}. Let \(B=P^l\), \(B'=P^r\), \(T=T(B)\), \(T'=T(B')\). For a chain \(\ch\) let \(R(\ch)\) be the event that \(\Pp(I\text{ is bad}\mid\HH(\ch))\ge\frac12\) for some \(I\in\hf(\ch)\). As \(\Reg(P)\) belongs to \(\HH(\ch)\),
\begin{equation}\label{eq:R}
 \Pp\bigl(R(\ch)\cap\Reg(P)\bigr)\le2\sum_{I\in\hf(\ch)}\Pp\bigl(I\text{ is bad},\,\Reg(P)\bigr).
\end{equation}

\subsection{What can be lost}

Let \(\mathcal U\) be the event that no cluster contains more than half of \(F\cap B\) and more than half of \(F\cap B'\). If \(\mathcal U\) does not occur, then \(T=T'\). If we use \(T\) or \(T'\) as a candidate for \(T(P)\), we get
\begin{equation}\label{eq:split}
 \ell(P)\le\frac{\ell(B)+\ell(B')}2+\frac12\,\mu(T,T')\,\ind\{T\ne T'\}\ind_{\mathcal U},\qquad\mu(T,T')=\frac{\min(|T\cap F\cap B|,|T'\cap F\cap B'|)}{|B|}.
\end{equation}

\begin{lemma}\label{lem:min}
Let \(\HH_1=\HH((P))\) for the chain \((P)\) of length \(1\). For large \(\beta\) and \(k\)
\[
 \E\bigl[\mu(T,T')\,\ind\{T\ne T'\}\bigm|\HH_1\bigr]\le4\beta^{-1/8}.
\]
\end{lemma}

\begin{proof}
We argue conditionally on \(\HH_1\). Pieces and hidden edges are those of the chain \((P)\). The hidden edges are the edges of \(\Lambda_0\) with both ends in \(F\cap P\), and their mean number is at most \(\beta\). If \(F\cap P=\emptyset\), there is nothing to prove. Otherwise choose \(x,y\in F\cap P\) independently and uniformly, independent of all else, and let \(T_x,T_y\) be their clusters. For a union \(\Delta\) of pieces let \(e(\Delta)\) be the number of hidden edges with an end in \(\Delta\), and \(W(\Delta)\) its mean for fixed \(\Delta\). Explore \(T_x\) from \(x\), piece by piece, by revealing the numbers of hidden edges on all pairs that meet the part found so far. Then \(e(T_x)-W(T_x)\) is the final value of a martingale, and its second moment is the mean of \(W(T_x)\), which is at most \(\beta\). The same holds for \(T_y\), and for \(T_x\cup T_y\), which can be explored from \(x\) and \(y\). So \(\E|e(\Delta)-W(\Delta)|\le\beta^{1/2}\) for these three random sets. If \(T_x\ne T_y\), then \(e(T_x\cup T_y)=e(T_x)+e(T_y)\), and for the mean number of hidden edges between two sets of this form we get
\[
 W(T_x)+W(T_y)-W(T_x\cup T_y)\le\sum_{\Delta\in\{T_x,\,T_y,\,T_x\cup T_y\}}|e(\Delta)-W(\Delta)| .
\]
With \(u(\Delta)=|\Delta\cap F\cap P|/n\) the left side is at least \(\beta(u(T_x)u(T_y)-2L/n)\). We take the mean over \(x,y\) and the hidden edges. Since \(|F\cap P|\le n\), a given cluster \(\Delta\) is \(T_x\) with probability at least \(u(\Delta)\). So
\[
 \E\sum_{\Delta\ne \Delta'}u(\Delta)^2u(\Delta')^2\le3\beta^{-1/2}+\frac{2L}n\le4\beta^{-1/2},
\]
where the sum is over the ordered pairs of different clusters. Here we used that \(L/n\le2^{-q}\le1/k\) and \(\beta\le C\log k\). If \(T\ne T'\), then \(\mu(T,T')\le2\min(u(T),u(T'))\le2(u(T)^2u(T')^2)^{1/4}\). By Jensen's inequality the claim follows, as \(2\cdot4^{1/4}<4\).
\end{proof}

\subsection{Charging a failure to a chain}

\begin{lemma}\label{lem:charge}
Let \(R_P=R((P))\). For large \(\beta\) and \(k\)
\[
 \Pp\bigl(\mathcal U\cap R_P^c\cap\Reg(P)\bigr)\le\sum_{a=2}^{\Gamma}\ \sum_{\ch}2e^{-c_3\beta(a-1)}\sum_{I\in\hf(\ch)}\Pp\bigl(I\text{ is bad},\,\Reg(P)\bigr)+3^{\Gamma-1}e^{-c_3\beta\Gamma},
\]
where the second sum is over the chains \(\ch\) of length \(a\).
\end{lemma}

\begin{proof}
Let \(\mathcal U\) and \(\Reg(P)\) occur. We claim that some \(S\) divides \(P\). A cluster that contains more than \(\frac9{10}\) of \(F\cap P\) misses at most \(0.101\,\vartheta n\) points of \(F\cap P\), and \(F\cap B\) and \(F\cap B'\) have at least \(0.495\,\vartheta n\) points each. So it contains more than half of both, which \(\mathcal U\) excludes. If the proportion of some cluster is between \(\frac1{10}\) and \(\frac9{10}\), let \(S\) be its intersection with \(F\). Otherwise all proportions are less than \(\frac1{10}\), and we collect clusters until their proportion is at least \(\frac1{10}\); it is then at most \(\frac15\). In both cases \(S\) divides \(P\), since \(0.099\ge\delta\).

By Lemma~\ref{lem:divide}, applied \(\Gamma-1\) times, there is a chain \((I_0,\dots,I_{\Gamma-1})\) such that \(S\) divides all its members. Let \(\ch_a=(I_0,\dots,I_{a-1})\). Suppose that \(R_P=R(\ch_1)\) does not occur. Then either \(R(\ch_\Gamma)\) does not occur, or there is an \(a\in\{2,\dots,\Gamma\}\) such that \(R(\ch_a)\) occurs and \(R(\ch_{a-1})\) does not.

In the first case we use Lemma~\ref{lem:chain} for each of the \(3^{\Gamma-1}\) chains of length \(\Gamma\). This gives the last term. In the second case let \(\ch\) be a chain of length \(a\), and \(\ch'\) the chain without its last member. By \eqref{eq:nested} both \(R(\ch)\) and \(R(\ch')\) belong to \(\HH(\ch')\). So by Lemma~\ref{lem:chain} for \(\ch'\)
\[
 \Pp\bigl(\text{some }S\text{ divides }I_0,\dots,I_{a-2};\ R(\ch)\cap R(\ch')^c\cap\Reg(P)\bigr)\le e^{-c_3\beta(a-1)}\,\Pp\bigl(R(\ch)\cap\Reg(P)\bigr).
\]
Now we use \eqref{eq:R} and sum over the chains of length \(a\), and over \(a\).
\end{proof}

\subsection{The recursion}

Let \(s+2q\le i\le s+8q-2\), and let \(\E_P\) denote the mean over all blocks \(P\) with \(|P|=2^{i+1}\). By \eqref{eq:split} the mean of \(\ell(P)\) is bounded by the mean of \(\frac12(\ell(B)+\ell(B'))\) and of \(\frac12\mu(T,T')\ind\{T\ne T'\}\ind_{\mathcal U}\). For the second term we distinguish whether \(\Reg(P)\) and \(R_P\) occur. As these events belong to \(\HH_1\), Lemma~\ref{lem:min} can be used on \(R_P\cap\Reg(P)\). So
\begin{equation}\label{eq:three}
 \ell_{i+1}\le\E_P\E\,\frac{\ell(B)+\ell(B')}2+4\beta^{-1/8}\,\E_P\Pp\bigl(R_P\cap\Reg(P)\bigr)+\E_P\Pp\bigl(\mathcal U\cap R_P^c\cap\Reg(P)\bigr)+\omega .
\end{equation}
Let \(I(P)\subset P\) be a block of length \(2^j\) in a fixed position relative to \(P\). If \(P\) runs through the blocks of length \(2^{i+1}\), then \(I(P)\) runs through different blocks of length \(2^j\). So the mean over \(P\) of a nonnegative function of \(I(P)\) is at most
\[
 \frac{|V|}{|V|-2^{i+1}}\le1+2\,\frac{2^{i+1}}{|V|}=1+4\cdot2^{i-s-8q}
\]
times its mean over all blocks of length \(2^j\). If \(\Reg(P)\) occurs, then all \(I\in\hf(\ch)\) are regular. The halves of \(I_b\) have length \(2^{i-b}\). Let
\[
 X_i=\max\{\ell_j:s+q\le j\le i\}.
\]
With \eqref{eq:bad}, \eqref{eq:R} and Lemma~\ref{lem:charge} we get from \eqref{eq:three}
\[
 \ell_{i+1}\le\bigl(1+4\cdot2^{i-s-8q}\bigr)\Bigl(1+C\beta^{-1/8}+C\sum_{a\ge2}a\,3^{a-1}e^{-c_3\beta(a-1)}\Bigr)X_i+3^{\Gamma-1}e^{-c_3\beta\Gamma}+\omega .
\]
For large \(\beta\) we have \(3e^{-c_3\beta}\le e^{-c_3\beta/2}\le\frac14\), and the sum over \(a\) is at most \(Ce^{-c_3\beta/2}\le C\beta^{-1/8}\). As \(\Gamma>q\),
\begin{equation}\label{eq:rec}
 X_{i+1}\le\bigl(1+4\cdot2^{i-s-8q}\bigr)\bigl(1+C\beta^{-1/8}\bigr)X_i+e^{-c_3\beta q/2}+k^{-2}\qquad(s+2q\le i\le s+8q-2).
\end{equation}
Here \(C\) depends on \(\theta\) only. These are fewer than \(6q\) steps, and the sum of \(2^{i-s-8q}\) over them is at most \(1\). By Lemma~\ref{lem:base}, \(X_{s+2q}\le C(\log k)k^{-\eps}\). So with \(i_1=s+8q-1\)
\begin{equation}\label{eq:final}
 \ell_{i_1}\le C\exp\bigl(Cq\beta^{-1/8}\bigr)\Bigl(\frac{\log k}{k^\eps}+q\,e^{-c_3\beta q/2}+\frac q{k^2}\Bigr).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let \(k\to\infty\) along the integers with \eqref{eq:AB}. Then \(L\to\infty\), so \(\beta=\frac38\lambda w\to\infty\), and \(q\) is of order \(\log k\). So \(\exp(Cq\beta^{-1/8})=k^{o(1)}\), however slowly \(w\) tends to infinity, and \(e^{-c_3\beta q/2}\le k^{-2}\) for large \(k\). By \eqref{eq:final}, \(\ell_{i_1}\to0\). So for large \(k\) there is a block \(I\) with \(|I|=|V|/2\) and
\[
 \E|T(I)\cap F\cap I|=\E|F\cap I|-|I|\,\E\ell(I)\ge\Bigl(\vartheta-\frac\theta4\Bigr)|I|\ge\frac\theta8|V| .
\]
Hence with probability at least \(\theta/16\) the graph \(G\) has a cluster with at least \((\theta/16)|V|\) points. Since \(|V|\to\infty\), Proposition~\ref{prop:below} gives \(\theta(\lambda')>0\) for some \(\lambda'<\lambda\). If \(\theta(\lambda_c)\) were positive, this would contradict the definition of \(\lambda_c\).
\end{proof}

\begin{remark}
The estimates of Sections~\ref{sec:chains} and~\ref{sec:level} hold if \(\beta\) is larger than a constant that depends on \(\theta(\lambda)\), \(C_0\) and \(\eps\). This constant is at least of order \(\theta(\lambda)^{-2}\), because \(c_3\beta\), with \(c_3\) of order \(\theta(\lambda)^2\), has to exceed \(\log3\), the entropy of the chains. If \(n^2J_n\to B\in(0,\infty)\), then \(\lambda_cB\,\theta(\lambda_c)^2=1\) \cite{P2}, so \(\beta\) is not large in this sense at \(\lambda_c\), and the two sections give nothing there. This is a limit of the method, since long intervals do contain clusters of positive density at \(\lambda_c\) \cite[Section~1.2]{P3}. For a larger \(\lambda\), with large \(\beta\), the two sections show that long intervals contain such clusters at this \(\lambda\), and nothing about smaller \(\lambda\). What must fail at \(\lambda_c\) is Proposition~\ref{prop:below}, which uses \eqref{eq:heavy} to join such clusters at a smaller \(\lambda\).
\end{remark}

\begin{remark}
Charging a failure to a chain is what allows \(w\) to grow slowly. If the probabilities that two blocks are not joined were simply added over the levels, there would be an error of order \(qe^{-cw}\), which tends to \(0\) only if \(w\) is at least of order \(\log\log k\).
\end{remark}

\section{A heavy tail on few distances}\label{sec:tail}

In this section we prove Theorem~\ref{thm:tail}. So let \(J_{D_i}=e^{-g(i)}\) and (a)--(c) hold for \(i\ge i_0\), where \(i_0\) may be enlarged. Two points of \(\{0,1\}^m\) are neighbours if they differ in one digit.

\subsection{Two more inputs}

\begin{lemma}[Harper; see {\cite[Lemma~2.3]{P4}}]\label{lem:harper}
If \(S\subset\{0,1\}^m\) and \(|S|\le2^m/2\), then at least \(\frac{\sqrt3}2|S|/\sqrt m\) points outside \(S\) have a neighbour in \(S\).
\end{lemma}

\begin{lemma}[{\cite[Lemma~2.5]{P5}}]\label{lem:sites}
Let \(p_0,\delta_1\in(0,1)\). There are \(\tau>0\) and \(m_0\) such that for \(m\ge m_0\) the following holds. Let \(F\subset\{0,1\}^m\) contain each point independently with probability \(p\ge p_0\). With probability at least \(1-\exp(-2^{m/2})\) we have \(|F|\ge p_02^m/2\), and for every \(B\subset\{0,1\}^m\) with \(|B|\le\tau2^m/m\) some component of \(F\setminus B\) contains all but at most \(\delta_12^m\) points of \(F\).
\end{lemma}

\subsection{Cubes}

The largest probability of a binomial distribution with parameters \(W-1\) and \(\frac12\) is at most \(C_*/\sqrt W\) with an absolute constant \(C_*\). We choose an integer \(W\), depending on \(A\) only, with \(\sqrt W\ge C_*e^{A+3}\). For \(r\ge i_0\) let \(Q_r=\{0,1\}^{(W-1)(r-i_0+1)}\), with coordinates \(z_{i,a}\), \(i_0\le i\le r\), \(1\le a<W\), and
\[
 x(z)=\sum_{i=i_0}^rv_iD_i,\qquad v_i=\sum_{a=1}^{W-1}z_{i,a}\in[0,W).
\]
A change of one coordinate moves \(x(z)\) by \(\pm D_i\). By (a) we can enlarge \(i_0\), depending on \(W\), such that the numbers \(v_i\) are determined by \(x(z)\), and \(0\le x(z)\le2WD_r\). Then \(W\) and \(i_0\) are fixed. Let \(\mu_r\) be the image of the uniform distribution on \(Q_r\) under \(z\mapsto x(z)\). The \(v_i\) are independent and binomially distributed, and they are determined by \(x(z)\). So for all large \(r\)
\begin{equation}\label{eq:max}
 \max_x\mu_r(\{x\})\le\Bigl(\frac{C_*}{\sqrt W}\Bigr)^{r-i_0+1}\le e^{-(A+3)(r-i_0+1)}\le e^{-(A+2)r}.
\end{equation}

\subsection{A renormalization with sparse sets}

\begin{lemma}\label{lem:renorm}
Let \(0<\theta_0\le1\). There are an integer \(R_0\ge2\), \(\rho_0\in(0,\frac12]\) and \(q_*\in(0,\frac14]\), depending on \(\theta_0\) and \(A\) only, such that the following holds. Let \(\lambda'>0\), let \(Y\subset\Z\) be a finite set, \(\mu\) a probability measure on \(Y\), and \(\chi\colon Y\to\{0,1\}\) a function of the edges inside \(Y\). For a translate of \(Y\) let \(\mu\) and \(\chi\) be defined by translation. Let \(j_0\ge\max(i_0,1)\) be such that \(D_{j_0}\ge4\,\mathrm{diam}(Y)\) and \(D_{i+1}\ge4R_0i^2D_i\) for \(i\ge j_0\). Suppose that under \(\Pp_{\lambda'}\)
\begin{enumerate}[label=(\roman*)]
\item with probability at least \(1-\rho_0\) some cluster \(T\) of \(Y\) satisfies \(\mu(\{\chi=1\}\setminus T)\le\theta_0^2/32\);
\item for \(j\ge j_0\) the variable \(X_j=\mu(\{x\in Y:\chi(x)=\chi(x+D_j)=1\})\), where \(\chi(x+D_j)\) refers to \(Y+D_j\), has mean at least \(\theta_0^2\), and for \(h\ge1\) the mean of \(h\) independent copies of \(X_j\) is less than \(\E X_j/2\) with probability at most \(q_*^h\);
\item \(\lambda'J_{D_{j_0+t}}\,\theta_0^2/(4\max\mu)\ge q_*^{-1}e^{-At}\) for all integers \(t\ge0\).
\end{enumerate}
Then \(\theta(\lambda')>0\).
\end{lemma}

\begin{proof}
Let \(R_n=R_0(n+1)^2\), \(a_n=j_0+2n\) and \(a_n'=a_n+1\). Let \(Y_0=Y\), \(\mu_0=\mu\). Let \(Y_{n+1}\) be the union of the sets \(Y_n+pD_{a_n}+p'D_{a_n'}\), \(0\le p,p'<R_n\), and \(\mu_{n+1}\) the mean of the corresponding translates of \(\mu_n\). Since \(a_n\ge n+1\), we have \(D_{i+1}\ge4R_nD_i\) for \(i\in\{a_n,a_n'\}\). By induction \(\mathrm{diam}(Y_n)\le D_{a_n}/4\), because
\[
 \mathrm{diam}(Y_{n+1})\le\frac{D_{a_n}}4+(R_n-1)(D_{a_n}+D_{a_n'})\le R_nD_{a_n'}\le\frac{D_{a_{n+1}}}4 .
\]
Here we used \(R_nD_{a_n}\le D_{a_n'}/4\). So the sets \(Y_n+pD_{a_n}+p'D_{a_n'}\) are disjoint, and \(Y_n\) consists of \(h_n=\prod_{k<n}R_k^2\) disjoint translates of \(Y\). Hence \(\max\mu_n=\max\mu/h_n\).

Let \(\delta_0=\theta_0^2/32\) and \(\delta_{n+1}=\delta_n+R_n^{-2}\). Call \(Y_n\) good if some cluster \(T\) of \(Y_n\) satisfies \(\mu_n(\{\chi=1\}\setminus T)\le\delta_n\), and let \(\pi_n\) be the probability that \(Y_n\) is not good. We choose \(R_0\) such that \(\sum_nR_n^{-2}\le\theta_0^2/32\) and \(R_0^2\ge2e^{2A}\). Then \(\delta_n\le\theta_0^2/16\) and \(h_n\ge(2e^{2A})^n\).

Let \(j\in\{a_n,a_n'\}\), and let \(Y_n\) and \(Y_n+D_j\) be good with clusters \(T,T'\). The \(\mu_n\)-measure of \(\{\chi(x)=\chi(x+D_j)=1\}\) is the mean of \(h_n\) independent copies of \(X_j\). So by (ii) it is at least \(\theta_0^2/2\), except with probability \(q_*^{h_n}\). Then the set of \(x\) with \(x\in T\) and \(x+D_j\in T'\) has measure at least \(\theta_0^2/2-2\delta_n\ge\theta_0^2/4\), and so at least \(\theta_0^2h_n/(4\max\mu)\) points. The edges of length \(D_j\) between \(Y_n\) and \(Y_n+D_j\) are independent of the edges inside these two sets. By (iii) with \(t=j-j_0\le2n+1\), \(T\) and \(T'\) are not joined with probability at most \(\exp(-q_*^{-1}e^{-A(2n+1)}h_n)\). So the two exceptional events together have probability at most
\[
 \zeta_n=q_*^{2^n}+\exp\bigl(-q_*^{-1}e^{-A}2^n\bigr).
\]

The \(R_n^2\) translates of \(Y_n\) in \(Y_{n+1}\) are good independently of each other. Suppose that at most one of them is not good, and that the clusters of good neighbours in the \(R_n\times R_n\) grid are joined. A grid without one point is connected, so all these clusters lie in one cluster of \(Y_{n+1}\), and \(Y_{n+1}\) is good. Hence
\[
 \pi_{n+1}\le R_n^4\pi_n^2+2R_n^2\zeta_n .
\]
Choose \(\rho_0\) with \(2\cdot4^6R_0^4\rho_0\le1\), and then \(q_*\) so small that \(2R_n^2\zeta_n\le\frac12\rho_0(R_0/R_{n+1})^6\) for all \(n\ge0\). As \(R_{n+1}\le4R_n\), induction gives \(\pi_n\le\rho_0(R_0/R_n)^6\le\frac12\).

Let \(M_n=\theta_0^2h_n/(4\max\mu)\). With probability at least \(\frac34\) we have \(\mu_n(\{\chi=1\})\ge\theta_0^2/2\), by (ii). So with probability at least \(\frac14\) some cluster of \(Y_n\) has \(\mu_n\)-measure at least \(\theta_0^2/2-\theta_0^2/16\ge\theta_0^2/4\), and then it has at least \(M_n\) points. By translation invariance the cluster of \(0\) has at least \(M_n\) points with probability at least \(\theta_0^2/16\). Since \(M_n\to\infty\), \(\theta(\lambda')\ge\theta_0^2/16\).
\end{proof}

\begin{proof}[Proof that \(0<\lambda_c<\infty\) in Theorem~\ref{thm:tail}]
The point \(0\) has on average at most \(2\lambda\sum_dJ_d\) open edges, so \(\theta(\lambda)=0\) if this is less than \(1\). For the upper bound we use Lemma~\ref{lem:renorm} with \(Y=\{0\}\), \(\chi=1\), \(\theta_0=1\) and a large \(j_0\). Here (i) and (ii) are trivial, and (iii) holds for large \(\lambda'\), since \(J_{D_{j_0+t}}\ge J_{D_{j_0}}e^{-At}\) by (b).
\end{proof}

\subsection{One cluster in a cube}

Let \(\theta=\theta(\lambda)>0\), \(K=\lambda J\) and \(\theta_0=\theta/4\), and let \(R_0,\rho_0,q_*\) be as in Lemma~\ref{lem:renorm}. Let \(\delta=\theta_0^2/256\), and let \(\tau\) be the constant of Lemma~\ref{lem:sites} for \(p_0=\theta/2\) and \(\delta_1=\delta\). Constants \(c,C\) may depend on \(\lambda,J,A,c_0,\theta\) and on what has been fixed so far, but not on \(r\) and not on the constant \(\kappa\) below.

\begin{proposition}\label{prop:cube}
There are arbitrarily large \(r\) for which there are integers \(r_+>r\), \(N\in[r_+D_{r_+},D_{r_++1}/4]\) and \(L\le D_r\), a number \(n_1>0\) and a translate \(x_*+x(Q_r)\subset Y=[1,N]\) with the following properties. Let \(\mu\) be the translate of \(\mu_r\), and for \(x\in Y\) let \(\chi(x)=1\) if \([x-L/4,x+L/4]\subset Y\) and the cluster of \(x\) in this interval has at least \(n_1\) points, and \(\chi(x)=0\) otherwise. Let \(\vartheta\) be the \(\Pp_\lambda\)-probability that the cluster of \(0\) in \([-L/4,L/4]\) has at least \(n_1\) points. Then
\begin{enumerate}[label=(\roman*)]
\item \([x-L/4,x+L/4]\subset Y\) for all \(x\in x_*+x(Q_r)\), and \(\vartheta\ge\theta/2\);
\item with \(\Pp_\lambda\)-probability at least \(1-\rho_0/2\) some cluster \(T\) of \(Y\) satisfies \(\mu(\{\chi=1\}\setminus T)\le4\delta\);
\item \(g(r_+)\le g(r)+C\log r\);
\item for \(j>r_+\) the variable \(X_j\) of Lemma~\ref{lem:renorm} has mean \(\vartheta^2\), and the mean of \(h\) independent copies of \(X_j\) is less than \(\vartheta^2/2\) with probability at most \(\exp(-\frac12\vartheta^4h\log^4r)\).
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Parameters.} For large \(r\) let \(N_i\) be as in (c), and let
\[
 m=\lceil4\log_2\log r\rceil,\quad l=r-m,\quad L=N_l,\quad n_1=r^{-A-1}e^{g(l)},\quad M=r^8e^{g(r)},
\]
\(r_+=\min\{j:g(j)\ge g(r)+(3A+10)\log r\}\) and \(N=N_{r_+}\). By (b), \(c_0\sqrt{r_+-1}\le Ar+C\log r\), so \(r<r_+\le Cr^2\). Also \(g(r_+)\le g(r)+C\log r\), which is (iii), and \(g(l)\ge g(r)-Am\). We have \(L\le D_{l+1}/4\le D_r\). By \eqref{eq:chi} and (c), \(\vartheta\ge\theta-16\lambda n_1\Phi(L)/L\ge\theta-16\lambda/r\ge\theta/2\). For \(x\in Y\) let \(\cl_x\) be the cluster of \(x\) in the graph induced on \(Y\).

\emph{The scale.} Let \(\kappa>0\) be a small constant, which will be chosen at the end, before \(r\). Let \(\rho(r)=\Pp_\lambda(n_1\le|\cl_0^\Z|<M)\). We claim that for arbitrarily large \(r\)
\begin{equation}\label{eq:scale}
 \rho(r)\le\frac\kappa{\sqrt r\,\log\log r}.
\end{equation}
This is the analogue of \cite[Lemma~6.1]{P5}, with the same proof. For some \(C_3\) the logarithms of \(n_1(r)\) and \(M(r)\) lie in \([g(r)-C_3\log r,\,g(r)+C_3\log r]\). Start with a large \(r_1\), and let \(r_{i+1}\) be the least \(r>r_i\) with \(g(r)\ge g(r_i)+3C_3\log r\). Then the intervals \([n_1(r_i),M(r_i))\) are disjoint, so \(\sum_i\rho(r_i)\le1\). By minimality and (b), \(g(r_{i+1})\le g(r_i)+3C_3\log r_{i+1}+A\). So \(c_0\sqrt{r_i}\le g(r_i)\le Ci\log r_i\) for large \(i\), and \(\sqrt{r_i}\log\log r_i\le Ci\log i\,\log\log i\). As \(\sum_i1/(i\log i\,\log\log i)=\infty\), the opposite of \eqref{eq:scale} cannot hold for all large \(r_i\). From now on \(r\) is a large number with \eqref{eq:scale}.

\emph{Small points and split pairs.} Call \(x\in Y\) \emph{small} if \(\chi(x)=1\) and \(|\cl_x|<M\). For a small \(x\) we have \(|\cl_x^\Z|\ge n_1\). So \(n_1\le|\cl_x^\Z|<M\), or \(|\cl_x|<M\) and \(\cl_x\) leaves \(Y\). By \eqref{eq:leave} the mean number of small points is at most \(N\rho(r)+2\lambda M\Phi(N)\), and by (c)
\[
 \frac{M\Phi(N)}N\le r^8e^{g(r)}r_+^Ae^{-g(r_+)}\le Cr^{8+2A-(3A+10)}\le Cr^{-2}.
\]
For \(i_0\le i\le r\) call a pair \(\{x,x+D_i\}\subset Y\) \emph{split} if \(\cl_x\ne\cl_{x+D_i}\) and both have at least \(M\) points. We have \(K_{D_i}\ge\lambda e^{-g(r)}\). Lemma~\ref{lem:ghost}, with \(E_d=0\) for \(d\ne D_i\) and \(E_{D_i}=\lambda e^{-g(r)}\), shows that the mean number of split pairs for given \(i\) is at most \(CN(e^{-g(r)}M)^{-1/2}=CNr^{-4}\).

\emph{Fibres.} Let \(x_0\in Y\). We write a point of \(Q_r\) as \((u,z)\), where \(z\in\{0,1\}^m\) consists of the coordinates \(z_{i,1}\), \(l<i\le r\), and \(u\) of all others, and \(x(u,z)\) for the corresponding point of \(x_0+x(Q_r)\). Except for a proportion \(C/r\) of the \(x_0\in Y\), the set \(x_0+x(Q_r)\) is contained in \(Y\), with the intervals \([x-L/4,x+L/4]\) around its points, because \(N\ge rD_r\). Averages over \(x_0\) are over the \(x_0\) for which this holds. By (a), for large \(r\) a sum \(\sum_{l<i\le r}\eps_iD_i\) with \(\eps_i\in\{-1,0,1\}\), not all \(0\), has absolute value at least \(\frac34D_{l+1}\ge3L\). So for given \(u\) the set \(F_u=\{z:\chi(x(u,z))=1\}\) contains the \(z\) independently of each other, with probability \(\vartheta\ge\theta/2\).

Let \(B_u\) be the set of the \(z\in F_u\) for which \(x(u,z)\) is small, or forms a split pair with \(x(u,z')\) for a neighbour \(z'\in F_u\) of \(z\). Call \(u\) \emph{good} if \(F_u\) has the property in Lemma~\ref{lem:sites} and \(|B_u|\le\tau2^m/m\). For given \((u,z)\) the points \(x(u,z)\) are different for different \(x_0\). So the mean proportion of the \(u\) that are not good, averaged over \(x_0\), is at most
\[
 \exp(-2^{m/2})+C\,\frac m\tau\bigl(\rho(r)+r^{-2}+mr^{-4}\bigr)\le\frac{C\kappa}{\sqrt r}
\]
for large \(r\), since \(m\le C\log\log r\) and \(2^{m/2}\ge\log^2r\). For good \(u\) take the component of \(F_u\setminus B_u\) in Lemma~\ref{lem:sites}. Its points are not small, and neighbours in it do not give split pairs. So all \(x(u,z)\) with \(z\) in the component are in one cluster \(T_u\) of \(Y\). It has at least \(M\) points, and it contains \(x(u,z)\) for all but at most \(\delta2^m\) of the \(z\in F_u\).

\emph{Two fibres.} Let \(u,u'\) be good and different in the coordinate \((i,a)\) only, so that \(x(u',z)=x(u,z)+D_i\), say, and suppose that \(T_u\ne T_{u'}\). If \(i\le l\), then \(\frac34D_{l+1}-2D_l\ge\frac12D_{l+1}\ge2L\), and the pairs \((\chi(x(u,z)),\chi(x(u',z)))\) are independent for different \(z\). If \(i>l\), then \(a\ge2\), and we use the \(z\) with \(z_{i,1}=0\) only. For these \(z\) all points \(x(u,z)\) and \(x(u',z)\) have distances at least \(3L\) from each other. By Harris' inequality \cite{Harris} \(\chi(x(u,z))=\chi(x(u',z))=1\) has probability at least \(\vartheta^2\). So outside an event of probability at most \(\exp(-c2^m)\) this holds for at least \(\vartheta^22^m/8\) of the \(z\). For at least \((\vartheta^2/8-2\delta)2^m\ge\vartheta^22^m/16\) of them we also have \(x(u,z)\in T_u\) and \(x(u',z)\in T_{u'}\), and this is a split pair. As the \(u\) have at most \(Wr\) coordinates, the mean number of such pairs \(\{u,u'\}\), divided by the number of all \(u\) and averaged over \(x_0\), is at most
\[
 Cr\bigl(r^{-4}+\exp(-c2^m)\bigr)\le Cr^{-2}.
\]

\emph{All fibres.} Suppose that no cluster of \(Y\) is \(T_u\) for at least a proportion \(1-3\delta\) of all \(u\). Then a proportion of more than \(\delta\) of the \(u\) is not good, or the good \(u\) can be divided into two sets, each with a proportion of at least \(\delta\), such that \(T_u\ne T_{u'}\) for \(u,u'\) in different sets. In the second case we apply Lemma~\ref{lem:harper} to the smaller set. A proportion of at least \(c\delta/\sqrt r\) of the \(u\) lies outside this set and has a neighbour in it, and each of these is not good or belongs to a pair \(\{u,u'\}\) as above. By Markov's inequality the probability of all this, averaged over \(x_0\), is at most
\[
 C\sqrt r\Bigl(\frac\kappa{\sqrt r}+r^{-2}\Bigr)\le2C\kappa
\]
for large \(r\). We choose \(\kappa\) such that this is at most \(\rho_0/2\). So for some \(x_0=x_*\) the probability is at most \(\rho_0/2\). Outside this event there is a cluster \(T\) that contains \(x(u,z)\) for all but a proportion of at most \(3\delta+\delta\) of the \((u,z)\) with \(\chi(x(u,z))=1\). This proves (i) and (ii).

\emph{Common points.} Let \(j>r_+\). As \(D_j\ge4N\), \(\chi(x)\) and \(\chi(x+D_j)\) are independent for \(x\in Y\), and \(\E X_j=\vartheta^2\). \(X_j\) is the mean over \(u\) of \(2^{-m}|\{z:\chi(x(u,z))=\chi(x(u,z)+D_j)=1\}|\), and for each \(u\) this is a mean of \(2^m\) independent terms. By Hoeffding's inequality and convexity the mean of \(h\) independent copies of \(X_j\) is less than \(\vartheta^2/2\) with probability at most \(\exp(-\vartheta^42^mh/2)\), and \(2^m\ge\log^4r\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tail}]
Let \(r\) be a large number from Proposition~\ref{prop:cube}. We verify the hypotheses of Lemma~\ref{lem:renorm} for some \(\lambda'<\lambda\), with \(Y=[1,N]\), \(\mu\) and \(\chi\) from the proposition, \(\theta_0=\theta/4\) and \(j_0=r_++1\). By (a), \(D_{i+1}\ge i^4D_i\ge4R_0i^2D_i\) for \(i\ge j_0\), and \(D_{j_0}\ge4N\).

\emph{(i) and (ii).} The event in Proposition~\ref{prop:cube}(ii) and \(\chi\) depend on finitely many pairs. So for \(\lambda'<\lambda\) close to \(\lambda\) the \(\Pp_{\lambda'}\)-probability \(\vartheta'\) that the cluster of \(0\) in \([-L/4,L/4]\) has at least \(n_1\) points is at least \(\theta/4=\theta_0\), and (i) holds, since \(4\delta\le\theta_0^2/32\) and \(\rho_0/2<\rho_0\). Under \(\Pp_{\lambda'}\) the variable \(X_j\) has mean \(\vartheta'^2\ge\theta_0^2\), and the estimate in Proposition~\ref{prop:cube}(iv) holds with \(\vartheta'\) in place of \(\vartheta\). So (ii) holds if \(\exp(-\frac12\theta_0^4\log^4r)\le q_*\).

\emph{(iii).} Let \(\lambda'\in[\lambda/2,\lambda]\) and \(t\ge0\). By (b) and Proposition~\ref{prop:cube}(iii), \(J_{D_{j_0+t}}\ge e^{-g(r_+)-A(t+1)}\ge r^{-C}e^{-Ar}e^{-At}\), and \(1/\max\mu\ge e^{(A+2)r}\) by \eqref{eq:max}. So the left side in (iii) is at least \(e^re^{-At}\) for large \(r\).

Hence \(\theta(\lambda')>0\).
\end{proof}

\begin{remark}
The set \(x_*+x(Q_r)\) has at most \(W^r\) points in an interval of length of order \(D_r\). So the proof does not show that some interval contains a cluster of positive density. The theorem does not cover \(g(i)\) that grow more slowly than \(\sqrt i\), such as \(J_{D_i}=i^{-2}\), or faster than linearly.
\end{remark}

\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}